\documentclass[11pt]{article}
\usepackage[margin=0.88in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Finite-distance gravity coefficient ambiguity under dynamic electric dipole polarizability},pdfauthor={Lin Tao}}
\newtheorem{theorem}{Theorem}
\title{Finite-distance gravity coefficient ambiguity under dynamic electric dipole polarizability}
\author{Lin Tao\\Independent Researcher, Shanghai, China}
\date{}
\begin{document}
\maketitle
\begin{abstract}
In a stipulated zero-temperature electric dipole-order Casimir--Polder model, we show that arbitrary finite exact separation records cannot identify an independent Newton coefficient when the identical polarizable objects have an unknown positive oscillator density. This remains true under fixed static polarizability and any prescribed finite polynomial moments. The proof uses independence of genuine differential response kernels modulo the calibration constraints and an exact positive nonlinear lifting. Complete large-distance records distinguish the coefficient; a fixed-width potential contrast gives a one-sided calibrated error of order $d^{-6}$ with explicit asymptotic coefficient. The results concern this dynamic dipole-order potential, not the full electromagnetic interaction or an experimental quantum-gravity witness.
\end{abstract}
\section{Model and decision problem}
The dynamical electric dipole term in the zero-temperature scattering expansion \cite[Sec.~VI.A, Eq.~(VI.6)]{rahi} has quartic retardation polynomial
$P(u)=3+6u+5u^2+2u^3+u^4$. In the electric isotropic case the sum of squares of the radial and two transverse propagation coefficients, after a common factor is removed, is $4(1+u)^2+2(1+u+u^2)^2=2P(u)$. We retain the complete frequency dependence of this term only, not higher multipoles or the full scattering determinant. Potential differences between branches are motivated by gravitational entanglement proposals \cite{bose,mv}, but our problem is an inverse question about exact raw potentials, not entanglement or an apparatus.

Fix $K,c>0$, $0<a<b$, and let both identical objects have
\begin{equation}
 \alpha_\rho(i\xi)=\int_a^b\frac{\rho(x)}{x+\xi^2}\,dx,\qquad
 C_r(\rho)=Kr^{-6}\int_0^\infty\alpha_\rho(i\xi)^2e^{-2r\xi/c}P(r\xi/c)\,d\xi .
\end{equation}
The constant $K$ includes physical unit and polarizability conventions. The unknown independent positive Newton coefficient is $g$ and
$V(g,\rho;r)=-g/r-C_r(\rho)$. The admissible real smooth nonnegative densities have known static value $\alpha_s=\int_a^b\rho(x)/x\,dx>0$ and any fixed finite collection of polynomial moments. Let $\rho_0$ be an admissible baseline with positive lower bound on a closed interval of positive length $J\subset(a,b)$, and $g_0>0$ an interior coefficient. Densities may change only by smooth compactly supported perturbations in $J^\circ$. The static and polynomial calibrations are preserved exactly.

\begin{theorem}\label{alias}
For every finite menu of distinct positive separations $r_1,\ldots,r_m$ there exists $\varepsilon_0>0$ such that for every $|\varepsilon|<\varepsilon_0$ another admissible density $\rho_\varepsilon$ satisfies
\[
 V(g_0+\varepsilon,\rho_\varepsilon;r_i)=V(g_0,\rho_0;r_i),\qquad 1\le i\le m.
\]
The radius may depend on the menu. Consequently no deterministic algorithm that terminates at the baseline after a finite number of exact raw-potential queries can recover $g$ exactly everywhere in this prior.
\end{theorem}

\section{Independence of the actual material responses}
We first differentiate the squared polarizability term, changing both identical objects by the same real $h$ in $C_c^\infty(J^\circ)$. The derivative is
\begin{equation}\label{row}
 DC_r(\rho_0)[h]=\int_J L_r(x)h(x)\,dx,\quad
 L_r(x)=2K r^{-6}\int_0^\infty
 \frac{\alpha_0(i\xi)e^{-2r\xi/c}P(r\xi/c)}{x+\xi^2}\,d\xi .
\end{equation}
Here $\alpha_0=\alpha_{\rho_0}>0$. The factor two follows from simultaneous variation. For each fixed positive separation the exponential envelope and $a>0$ justify the integral exchanges; in a finite-dimensional perturbation family the map is exactly quadratic.

Suppose
\[
 \sum_i d_i L_{r_i}(x)+Q(x)+\beta_0/x=0
\]
on $J^\circ$, where $Q$ is a polynomial in the span of the calibrations. The $L_r$ extend holomorphically to $\Re x>0$ by local dominated analyticity, hence the identity holds for every positive real $x$. At zero, the bounded frequency weight and $\int_0^\infty (x+\xi^2)^{-1}d\xi=\pi/(2\sqrt{x})$ imply $L_r=O(x^{-1/2})$. Multiplying by $x$ and letting $x\downarrow0$ yields $\beta_0=0$. At infinity the integrable weight yields $L_r=O(x^{-1})$, hence $Q=0$.

The remaining sum is the Stieltjes transform of the finite signed measure $\nu$ obtained by pushing
\[
 2K\alpha_0(i\xi)\sum_i d_i r_i^{-6}e^{-2r_i\xi/c}P(r_i\xi/c)\,d\xi
\]
forward under $s=\xi^2$. If this transform is zero on $x>0$, its derivatives at $x=1$ give all integrals $\int(1+s)^{-j}d\nu=0$, $j\ge1$. Dominated convergence in $x\int(x+s)^{-1}d\nu$ at infinity gives $\nu([0,\infty))=0$. Push forward once more by $s\mapsto(1+s)^{-1}$ into $[0,1]$. The resulting finite signed measure annihilates every polynomial and hence every continuous function by uniform polynomial approximation. It is zero; injectivity of both transformations yields $\nu=0$ and the continuous exponential-polynomial sum vanishes pointwise because $\alpha_0>0$.

Order the $r_i$ increasingly. Divide that sum by $e^{-2r_1\xi/c}\xi^4$ and let $\xi\to\infty$. Only the first term survives, giving $d_1 r_1^{-6}(r_1/c)^4=0$. Thus $d_1=0$; induction gives all $d_i=0$. In particular if $Q_1,\ldots,Q_k$ are a basis for the polynomial calibration span, then
\[
 Q_1,\ldots,Q_k,\quad x^{-1},\quad L_{r_1},\ldots,L_{r_m}
\]
are independent on the actual slack interval. This proof requires the distinct separations in the true dynamical kernel, not any numerical rank test.

\section{Exact nonlinear aliases}
\begin{proof}[Proof of Theorem~\ref{alias}]
The integration map against the independent testing functions from $C_c^\infty(J^\circ;\mathbb R)$ to $\mathbb R^{k+1+m}$ is onto. Otherwise a nonzero annihilator of its range would give a distributional dependence, which for continuous testing functions is a pointwise dependence. Choose $h_i$ with all calibration components zero and $\int L_{r_j}h_i=\delta_{ij}$.

Set $\rho_{\mathbf t}=\rho_0+\sum_i t_i h_i$. For sufficiently small $\mathbf t$ it is nonnegative and unmodified outside the compact supports. All calibration values are exactly fixed. Define
\[
 H_i(\varepsilon,\mathbf t)=V(g_0+\varepsilon,\rho_{\mathbf t};r_i)
                      -V(g_0,\rho_0;r_i).
\]
This is a polynomial of degree at most two; $H(0,0)=0$ and $D_{\mathbf t}H(0,0)=-I$. The real implicit function theorem supplies $\mathbf t(\varepsilon)$ with $H=0$ on some interval about zero. Shrink the interval so the material remains nonnegative and $g_0+\varepsilon>0$. The aliases are exact, not equality only of linearized data.

For a deterministic adaptive querying rule terminating at the baseline, collect its finite actual menu, deleting duplicates. The constructed world gives exactly the same answer at each queried separation. By induction on the transcript the rule makes the same choices, stops at the same step and outputs the same value. It thus cannot be correct at both worlds. Any fixed calibrated linear combination of the raw measurements is also matched.
\end{proof}

In particular on any frozen menu, the two-point worst absolute error is at least $|\varepsilon|/2$ for a chosen nonzero admissible $\varepsilon$; this is not a uniform bound as the menu moves. Nor do we infer a randomized lower bound.

\paragraph{An explicit one-tag check.}
If the moments are prescribed through degree $n\ge0$, choose a nonzero nonnegative $\psi\in C_c^\infty(J^\circ)$ and $h=-x\psi^{(n+2)}$. Integration by parts annihilates $\int h/x$ and every $\int x^j h$ for $j\le n$. For $m=n+2$,
\[
 \partial_x^m\frac{x}{x+\xi^2}
 =(-1)^{m+1}\frac{m!\xi^2}{(x+\xi^2)^{m+1}} .
\]
The signs in the integration by parts yield $\ell=\int L_r h>0$. Put
\[Q_h=Kr^{-6}\int_0^\infty\alpha_h(i\xi)^2e^{-2r\xi/c}P(r\xi/c)d\xi>0.\]
Its strict positivity follows from the same Stieltjes injectivity as above since otherwise $h=0$. For a change $\varepsilon$ the exact one-tag equation is $Q_h t^2+\ell t+\varepsilon/r=0$. Its branch
\[
 t=-\frac{2\varepsilon/r}{\ell+\sqrt{\ell^2-4Q_h\varepsilon/r}}
\]
is real near zero and tends to zero, hence preserves positivity. This corroborates the nonlinear lifting directly.

\section{Large-distance discrimination and sharp contrast bias}
\begin{theorem}\label{far}
For the same prior, complete noiseless arbitrarily large-distance data identify $g$ via $-rV(r)\to g$. For fixed $\Delta>0$, $d>\Delta$, define
\[
 A(d)=2V(d)-V(d-\Delta)-V(d+\Delta),\qquad
 \widehat g(d)=\frac{d(d^2-\Delta^2)}{2\Delta^2}A(d).
\]
Then $\widehat g(d)>g$ and, uniformly under the fixed static calibration and $a>0$,
\[
 \widehat g(d)-g\sim161Kc\alpha_s^2 d^{-6}\quad(d\to\infty).
\]
\end{theorem}
\begin{proof}
Positivity gives $0<\alpha(i\xi)\le\alpha_s$, and
$0\le\alpha_s-\alpha(i\xi)\le\alpha_s\xi^2/a$.
Changing variables $u=r\xi/c$ and using the finite exponential polynomial integral gives
\[
 0<C_r\le\frac{23}{4}Kc\alpha_s^2r^{-7},\qquad
 r^7C_r\to\frac{23}{4}Kc\alpha_s^2 .
\]
In fact $\int_0^\infty e^{-2u}P(u)du=23/4$ by the factorial moments. Uniform convergence follows from the bound on $\alpha_s-\alpha$. Thus the error in $-rV$ is at most $(23/4)Kc\alpha_s^2 r^{-6}$.

To control the second contrast, differentiate twice at fixed $\xi$ using the locally integrable exponential envelope. If $D=\partial_u-2$,
\begin{align*}
 C_r''&=Kr^{-8}\int_0^\infty\alpha(i\xi)^2e^{-2u}Q_2(u)\,d\xi,\quad u=r\xi/c,\\
 Q_2&=42P-12uDP+u^2D^2P\\
 &=126+252u+232u^2+128u^3+50u^4+16u^5+4u^6.
\end{align*}
Every coefficient is positive, and its exponential moment is $322=56(23/4)$. The same substitution and static bound yield
\[
 0<C_r''\le322Kc\alpha_s^2r^{-9},\qquad
 r^9 C_r''\to322Kc\alpha_s^2
\]
uniformly in the specified prior. Twice applying the fundamental theorem of calculus,
\[
 C_{d-\Delta}+C_{d+\Delta}-2C_d
 =\int_{-\Delta}^{\Delta}(\Delta-|s|)C''_{d+s}\,ds.
\]
This is positive, bounded by $322Kc\alpha_s^2\Delta^2(d-\Delta)^{-9}$ and asymptotic to $322Kc\alpha_s^2\Delta^2d^{-9}$. The Newton component of $A$ is exactly $2g\Delta^2/[d(d^2-\Delta^2)]$. Multiplying by the specified normalization proves the claimed asymptotic and sign.
\end{proof}

The contrast calculation distinguishes exact identification from arbitrary finite accuracy: a single sufficiently distant exact raw-potential value approximates $g$ to prescribed accuracy under the static cap, but need not identify it exactly. A phase-only experiment with error, unwrapping and calibration would require separate modeling.

\section{Scope}
The results apply to arbitrary finite menus of the stipulated electric dipole-order zero-temperature potential, with unknown positive oscillator density and an independently variable Newton coefficient. The same density changes for both bodies; neither independent material controls nor signed physical polarizabilities are used. The calibration prior is explicit. Our mathematical contribution concerns exact nonlinear finite-record aliasing and the far-distance contrast error, not the established dipole interaction law or a claim that real materials freely realize every density in this model. Higher multipoles, full dielectric spheres, shielding, finite temperature, uniform finite-noise design and quantum-mediator questions lie outside the result.

{\small\noindent\textbf{Use of AI and contact.} ChatGPT extensively assisted mathematical research, proof development, manuscript preparation and checking under the author's direction. \texttt{lintao\_mailbox@163.com}; ORCID 0009-0004-1291-515X.\par}

\end{document}